\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Hecke modifications and collision obstructions in arithmetic geometry},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}

\newcommand{\OO}{\mathcal O}

\newcommand{\one}{\mathbf 1}

\newcommand{\cH}{\mathcal H}

\newcommand{\ph}{\varphi}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Bun}{Bun}

\title[Hecke modifications and collisions]{Hecke modifications and collision\\obstructions in arithmetic geometry}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{}
\begin{document}
\begin{abstract}
We study ordered modifications of lattices with a fixed identification on a
common localization. For a periodic chain with fixed incidence of the
translated divisors we construct compatible intermediate bundles at all
integer cuts, provided the local modification types agree up to central
twists. In a moving family the corresponding choice can fail even for
a four-step chain with prescribed closure. We compute the graph of
interchange for a lower modification followed by an upper line as an
explicit blow-up and construct the reversed universal chain there.
For higher ranks the opposite flags form a linked Grassmannian. We also prove a rigidity theorem for finite modifications compatible
with independent translations.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

A modification specifies an isomorphism outside a divisor. Two
successive modifications specify more than their composite. For example
an elementary modification followed by its inverse has trivial composite
and can still carry a varying flag. For a periodic chain there is a
further question. Can one perform the steps in every order, using the
same intermediate bundle whenever two orders have performed the same
set of steps?

For disjoint divisors the answer follows by gluing. A collision of
divisors introduces two issues. Even at fixed incidence one has to
make the choices at different periods agree. In a moving family the
unique choices made at disjoint points may have incompatible limits.
We treat these questions at the level of bundles and rational maps.

\subsection{A local calculation}
Take the affine line with coordinate $t$ and two sections $0,x$.
Start with a free module of rank $n=r+s$ and lower its first $r$
directions at zero. In the new basis choose an upper line $[a:b]$
at $t=x$, where $a$ and $b$ have respectively $r$ and $s$ entries.
For $x\ne0$ the line for the opposite order is
\begin{equation}\label{map}
                            [xa:b].
\end{equation}
For $x=0$ and $b=0$ the formula loses the direction of approach.

\begin{theorem}\label{intro}
Suppose $r,s>0$. On $\mathbb A^1_x\times\mathbb P^{n-1}$ the graph
closure of \eqref{map} is the blow-up of
$\{0\}\times\mathbb P^{r-1}$. On it there is a universal reversed
chain with the original endpoints. Its exceptional fibre over
$(0,[a:0])$ is $\mathbb P^s$. No regular rule on the original
parameter space reverses all the chains. The obstruction persists
after adjoining their actual inverses in reverse order to impose
a prescribed periodic closure.
\end{theorem}

The graph calculation is elementary. The point of keeping the modules
is to show that resolution of the line also resolves the second step
with its prescribed type. Section~\ref{sec:graph} gives equations and
checks the quotient even over the exceptional divisor. We prove a
corresponding flag criterion for a higher dimensional upper modification.

\subsection{Two forms of compatibility}
Let $F$ be an invertible operation on bundles and divisors obtained
by pullback along an automorphism. For the arithmetic application it
models simultaneous Frobenius transport. Given $m$ events per period,
write $D_{i,h}=F^h D_i$ for the event at label $i$ and period $h$.
A history is an assignment at all $v\in\Z^m$ such that a unit step
in direction $i$ modifies the bundle at $D_{i,v_i}$. It is periodic
under $v\mapsto v+\one$, with transport $F$.

\begin{theorem}\label{introhist}
Suppose that the translated divisors on a fixed stratum are pairwise
equal or disjoint, with no return in one label. If the steps at each
equal divisor have a common type after specified central twists, a
closed ordered staircase admits a functorial periodic history extending
it. The construction is compatible with base changes preserving the
stated incidence and the Cartier conditions.
\end{theorem}

There is a stronger requirement one might impose. One could ask that
every vertex be the translate of a single lattice with all partial
comparisons defined off one mark each. In Section~\ref{sec:rigidity}
we prove that in a finite modification class this condition forces
rigidity under suitable prime-divisor hypotheses. This explains why
it is useful to impose the single-divisor condition on the arrows
of a history.

\subsection{Context}
We use the elementary convolution description of modifications, as
in the theory of the affine Grassmannian \cite{Zhu}, and the moving
arithmetic labels of \cite{DA}. The analogue in mixed characteristic
motivates the Cartier hypotheses below. See also \cite{SW}. Our
negative result concerns a regular choice of intermediate bundles.
It does not obstruct a commutativity constraint obtained by fusion
of sheaves. In particular we make no assertion against geometric Satake.
The rank-two specialization of \eqref{map} already appears in
\cite{DA}. The graph resolution, its quotient calculation and the
periodic extension question are the subjects here.

\section{Ordered chains}

\subsection{Divisors and rational identifications}
Let $X$ be a scheme and $D$ an effective Cartier divisor with ideal
$J=\OO_X(-D)$. A modification from $M$ to $N$ at $D$ is an isomorphism
on $X\setminus D$ between the restrictions of these vector bundles.
For several divisors we use the complement of their union, which
is the complement of their sum as Cartier divisors. We retain
multiplicities in the ideal of the sum.

Locally, with regular equation $z$ for $D$, the comparison identifies
$N$ with a lattice inside $M[1/z]$. A lattice here is a finite locally
free submodule which generates after the indicated localization.
Restriction to the complement is faithful on maps between vector
bundles. Indeed if a matrix becomes zero after inverting $z$, its
entries are killed by powers of a non-zero-divisor. We use this
observation also for products of equations.

\begin{definition}
For a word $(D_1,\ldots,D_l)$ an ordered chain is a list of vector
bundles $M_0,\ldots,M_l$ and modifications $g_j$ from $M_{j-1}$ to
$M_j$ at $D_j$. A morphism is a family of maps commuting with the
comparisons on their domains. We take the maximal subgroupoid when
parametrizing choices of intermediate bundles. An empty word has
just its initial vertex.
\end{definition}

We may prescribe an identification on a smaller open $U$ disjoint
from the divisors, or on a common localization in the affine formulation.
For this purpose fix a bundle $C$ there. A matching is an isomorphism
$\alpha_j:C\to M_j|_U$ such that
\begin{equation}\label{match}
                      \alpha_j=g_j|_U\,\alpha_{j-1}.
\end{equation}
The same notation applies when $C$ has first been pulled back from a
boundary. All statements involve its fixed realization on $U$.

\begin{lemma}\label{transport}
For a prescribed initial matching, forgetting the other matchings
is an equivalence with the category of underlying chains with this
initial datum. If a final matching is prescribed, the image is cut
out by the product of \eqref{match}. The analogous assertion for
a final isomorphism with a specified pullback of the source requires
compatibility with that isomorphism.
\end{lemma}
\begin{proof}
Recursively apply \eqref{match}. It determines an isomorphism at
every vertex. A morphism preserving the initial matching preserves
them all by the commutative squares on $U$. This defines the inverse
functor and proves the assertion with endpoints.
\end{proof}

\subsection{Bounds and elementary steps}
In the notation of a single step, bounds $a,b\ge0$ mean
\[
                        J^b M\subset N\subset J^{-a}M .
\]
They say precisely that the two maps obtained by clearing these poles
are regular. Each finite matrix over a principal localization and its
inverse have such bounds locally. Composition multiplies the bounding
ideals, by applying the inclusions in succession. To pull back a bound
we pull back the cleared maps. The composites remain multiplication by
the appropriate equations, so the inclusions remain injective under
any base change preserving the Cartier property.

A lower step of rank $r$ is given by a locally free rank $r$ quotient
$M|_D\to Q$ and the lattice
\[
                    M^-=\ker(M\to i_*Q),\qquad i:D\to X .
\]
An upper step along a rank $r$ subbundle $L\subset M|_D$ with locally
free quotient is given by the inverse image of
$L\otimes\OO_D(D)$ in $M(D)$ under reduction modulo $M$.
This latter description avoids a choice of generator of the normal line.

\begin{lemma}\label{adapt}
The two steps give vector bundles and commute with every base change
preserving the divisor as an effective Cartier divisor. The inverse
of a lower step is an upper step and conversely.
\end{lemma}
\begin{proof}
Locally along $D$ choose bases adapted to the quotient or subbundle.
Lift the basis matrix to the ambient ring and shrink where its
determinant is invertible. For the lower step replace $r$ basis vectors
by their products with $z$. For the upper step divide the chosen
vectors by $z$. Regularity proves freeness and the same description
works after the stated base changes. Inverting the replacement recovers
the source, giving the inverse statement.
\end{proof}

\subsection{Convolution}
Denote the groupoid of chains by $\cH(D_1,\ldots,D_l)$ and use
source and target maps to the groupoid of bundles. Concatenation is
the equivalence
\[
 \cH(\mathbf D,\mathbf D')\simeq
 \cH(\mathbf D)\times_{\Bun(X)}\cH(\mathbf D')
\]
with a fibre product of groupoids. Indeed a chosen isomorphism of
the two central vertices transports the first comparison of the
second chain. Different presentations of this identification give
canonically isomorphic chains. This construction and cutting a chain
are quasi-inverse. Three or more words give the same list of vertices
with identifications at the cuts for every bracketing. The associativity
pentagon therefore holds, with the empty word as unit.

There is also a map which forgets the middle vertices, composing the
arrows off the sum of the divisors. It usually loses information.

\begin{proposition}\label{disjoint}
For two disjoint divisors $D,E$ and fixed endpoints, composition
identifies two-step modifications with modifications off $D+E$.
One can impose bounds separately at $D$ and $E$. The construction
is compatible with any further decomposition into disjoint blocks.
\end{proposition}
\begin{proof}
For a composite $M\dashrightarrow N$, glue $M$ on $X\setminus D$
to $N$ on $X\setminus E$ by the composite on the intersection.
These opens cover. The result is a middle bundle with the two
comparisons, and every possible middle bundle is identified with it
by those comparisons. Bounds can be read in these charts.
For several blocks use the complement of all supports except one,
together with the common complement. All required identifications
are the original ones there. Uniqueness gives compatibility.
\end{proof}

\begin{example}
If $D=E$ and we lower by a rank $r$ quotient and return by its
inverse, the composite is the identity. With the source fixed
and the composite fixed, these chains are classified by the
Grassmannian of rank $r$ quotients of $M|_D$. Indeed the first
lattice recovers the quotient, and an isomorphism with fixed source
must be the rational identity. For a rational point on a curve and
$0<r<\operatorname{rk}M$ this already gives a positive-dimensional
fibre. A single repeated ideal $J^m$ likewise retains the layers
$J^a/J^{a+1}$, $0\le a<m$, in $\OO_X/J^m$. They are invisible on
the common complement.
\end{example}

\section{The graph of interchange}\label{sec:graph}

\subsection{The parameter space}
Work over a field $k$, without any hypothesis on its characteristic.
Let $V=V_1\oplus V_2$ with $\dim V_1=r>0$, $\dim V_2=s>0$.
We use projective spaces of lines. On
$Y=\mathbb A^1_x\times\mathbb P(V)$ consider the affine line with
coordinate $t$, and set
\[
            M=V[t],\qquad M^-=(t V_1)[t]\oplus V_2[t].
\]
The notation includes scalar extension to the base. The tautological
line $[a:b]$ in the lowered basis gives the upper step
\begin{equation}\label{upper}
             B=M^-+\OO_Y[t]\frac{t a+b}{t-x}.
\end{equation}
The formula is given on any trivialization of the tautological line.
Replacing the generator by a unit multiple leaves $B$ unchanged.
For $x$ invertible, Proposition~\ref{disjoint} forces the first upper
line for the opposite order to be $[x a:b]$.

Write $\Gamma$ for the schematic closure of the graph of this map
on $x\ne0$. Let $Z$ be the closed subscheme defined by $x=0,b=0$.

\begin{proposition}\label{blow}
There is a canonical isomorphism
$\Gamma\simeq\operatorname{Bl}_Z Y$. Over a point $[a:0]$ of $Z$
the second projection maps the exceptional fibre isomorphically to
$\mathbb P(ka\oplus V_2)\subset\mathbb P(V)$.
\end{proposition}
\begin{proof}
On a chart $a_j=1$ the base ideal of the linear system giving the
rational map is $(x,b_1,\ldots,b_s)$. Where some $b_i$ is a unit
the map has no base point. Locally the Rees algebra of this ideal
is the graded subalgebra generated by the entries of $(xa,b)$
times a variable of degree one. Its relative Proj is the closure of
the graph, since the base chart is integral and $x\ne0$ is dense
in the blow-up. This proves the claimed description. Compare
\cite{Blow}.

For additional detail, on $a_j=1$ the blow-up records
$[u:v_1:\cdots:v_s]=[x:b_1:\cdots:b_s]$ off the centre. Its map
to the second projective space is
\[
                            [u a:v].
\]
On the chart $u=1$ one has $b_i=xv_i$. On the chart $v_i=1$
one has $x=b_i u$ and $b_h=b_i v_h$. These charts show that the
fibre at the centre is projective $s$-space with the stated linear
embedding, including its scheme structure.
\end{proof}

\subsection{The second quotient}
Denote by $[c:d]$ the reversed upper line on $\Gamma$ and put
\[
                  N=M+\OO_\Gamma[t]\,z,\qquad
                  z=\frac{c+d}{t-x}.
\]
Locally there is a scalar $\lambda$ with $(xa,b)=\lambda(c,d)$.
Consequently
\begin{equation}\label{incl}
                   \frac{ta+b}{t-x}=a+\lambda z,
             \qquad B\subset N .
\end{equation}
This inclusion by itself would not imply that the quotient is locally
free on the divisor at zero.

\begin{proposition}\label{second}
The quotient $N/B$ is annihilated by $t$ and is a vector bundle of
rank $r$ on the section $t=0$. The two steps $M\to N\to B$ are
respectively an upper line and a lower step of rank $r$, universally
under base change on $\Gamma$.
\end{proposition}
\begin{proof}
Modulo $M^-$ the module $N$ is generated by $V_1$ and $z$, with
relations $t V_1=0$ and $(t-x)z=c$. Indeed the presentation of
$N$ by $M$ and $z$ has the sole new relation $(t-x)z=c+d$,
as $c+d$ spans a direct summand. Passing to $B$ adds the relation
$a+\lambda z=0$.

Where $\lambda$ is a unit, eliminate $z$. The relation for $tz$
is automatic since $xa=\lambda c$. The quotient is $V_1$ over the
base, with $t$ acting by zero. Near the exceptional divisor choose
$a_j=1$ and the coordinates of Proposition~\ref{blow}. Then
$c=u a$ and $x=\lambda u$. Hence
\[
                       tz=xz+c=u(\lambda z+a)=0 .
\]
The quotient is the free module on $V_1$ and $z$ modulo the single
unimodular relation $a+\lambda z$. It has rank $r$. These arguments
are equations and eliminations by units and work over any base change.
By Lemma~\ref{adapt} the inclusion is the asserted lower step.
\end{proof}

\subsection{The functor represented by the graph}
The resolution has a universal property even on families contained
in the collision. We require intermediate lattices with their rational
identifications and with the two indicated elementary types.

\begin{theorem}\label{universal}
For $Y$-schemes the functor of reversed chains with fixed source,
fixed endpoint \eqref{upper} and prescribed rational identity is
represented by $\Gamma$.
\end{theorem}
\begin{proof}
An upper line with its rational comparison determines $[c:d]$.
The condition $B\subset N$ implies $(xa,b)=\lambda(c,d)$, by
reduction of the numerator at $t=x$. The scalar is unique locally
for fixed generators, since the line is a subbundle. The lower
condition says $tN\subset B$. In $N/B$ it says in particular
that $c+xz=0$.

In the presentation above the underlying base module of $N/M^-$
is free on $V_1$ and $z$, with $tz=c+xz$. This formula defines
an endomorphism of the free base module and verifies the presentation
in both directions. The additional relation $a+\lambda z$ has
$t$-multiple $\lambda(c+xz)=x(a+\lambda z)$, using $xa=\lambda c$.
Thus its base span already gives all relations in the quotient.
Consequently $(c,x)$ is a scalar multiple of $(a,\lambda)$.
On $a_j=1$ write this scalar as $u=c_j$. We obtain
\[
             c=ua,\qquad x=\lambda u,\qquad b=\lambda d .
\]
Since $(c,d)$ is unimodular, so is $(u,d)$. These are exactly the
blow-up equations in the charts of Proposition~\ref{blow}. Where a
$b_i$ is a unit, $\lambda$ is a unit and the graph is already forced.
The construction is independent of the chosen generators by uniqueness
of the point of the graph inside the product of projective spaces.
Proposition~\ref{second} gives the converse. Automorphisms inducing the
identity on the common localization are trivial by regularity.
\end{proof}

\subsection{No section on the original family}
Fix nonzero basis vectors $a_0\in V_1$, $b_0\in V_2$. On
$\Spec k[[x]]$ take $a=a_0$ and $b=\epsilon x b_0$ for
$\epsilon=0,1$. Both give the same ordered chain at the special
point. On the generic point the reversed lines are
\[
                        [a_0:0],\qquad [a_0:b_0].
\]
Their extensions to the trait are unique by separatedness of
projective space. They have different special values, so no regular
rule on $Y$ can choose the reversed chain. This proves the
nonperiodic assertions of Theorem~\ref{intro}.

For an individual family with schematically dense locus $x\ne0$,
a reversal exists precisely when the family lifts to the blow-up.
More explicitly, on $a_j=1$ the pulled back ideal $(x,b_1,\ldots,b_s)$
must be invertible. In fact a lift gives a principal ideal generated
locally by $\lambda$ in the equations above. Since $x=\lambda u$
and $x$ is regular by schematic density, $\lambda$ is regular.
The converse is the universal property of the blow-up \cite{Blow}.
The density assumption cannot be suppressed in this ideal criterion since
a constant family at the centre has many lifts and its pulled back
ideal is zero.

\section{Upper flags of arbitrary rank}

\subsection{Two incidence conditions}
Let $W$ be a subbundle of rank $q$ of $V$ in the lowered basis,
and let $W'$ be a subbundle of the same rank in the original basis.
Their quotients in $V$ are required to be locally free. Write $B(W)$
and $N(W')$ for the upper modifications of $M^-$ and $M$ respectively.
In place of \eqref{map} introduce two maps
\[
        f_x=\begin{pmatrix}x&0\\0&1\end{pmatrix},
        \qquad
        g_x=\begin{pmatrix}1&0\\0&x\end{pmatrix}
\]
in block notation on $V_1\oplus V_2$. Their product in either order
is $x$ times the identity.

\begin{proposition}\label{incidence}
The two steps from $M$ through $N(W')$ to $B(W)$ have the required
upper and lower types if and only if
\begin{equation}\label{inc}
                    f_x W\subset W',\qquad g_x W'\subset W .
\end{equation}
These equations represent the functor of such choices by a closed
subscheme of the product of Grassmannians over $\mathbb A^1$.
\end{proposition}
\begin{proof}
The first condition says $B(W)\subset N(W')$ by taking the residue
of $(ta+b)/(t-x)$ for $(a,b)\in W$. For the second, multiply the
upper generator $(c+d)/(t-x)$ of $N(W')$ by $t$. In the lowered
basis its numerator has coordinates $(c,td)$ and thus residue
$(c,xd)$. Since $tM\subset M^-$, this is precisely the test for
$tN(W')\subset B(W)$.

It remains to check the rank and flatness of the lower quotient.
Modulo $M^-$ the underlying module on the parameter base for $N(W')$
is $V_1\oplus W'$, by the presentation used in
Theorem~\ref{universal}, now with one generator for each basis element
of $W'$. The submodule $B(W)/M^-$ is the image of
\[
                  W\to V_1\oplus W',\quad (a,b)\mapsto(a,f_x(a,b)).
\]
Projection of the first component to $V_1$ and of the second to $V_2$
recovers the original subbundle inclusion $W\subset V$. This map is
therefore locally split injective. Its cokernel is locally free of
rank $r$, and the second incidence condition kills the action of $t$
on it. Both conditions are vanishing of maps to tautological quotient
bundles, proving representability and compatibility with base change.
\end{proof}

\subsection{Fibres at equality}
Over a field at $x=0$ put $A=W\cap V_1$, $B_2=\operatorname{pr}_2 W$
and $a=\dim A$. Then $\dim B_2=q-a$. Conditions \eqref{inc} become
\[
                       B_2\subset W'\subset A\oplus V_2 .
\]
Thus the fibre of the choices of reversal, with $W$ fixed, is
\[
               \operatorname{Gr}\bigl(a,A\oplus(V_2/B_2)\bigr).
\]
Here the Grassmannian parametrizes subspaces of the indicated dimension.
The same description applies on any locus where the kernel and image
are subbundles commuting with base change. The fibre dimension is
$a(s-q+a)$. In particular the upper line case has a unique reversal
when $a=0$ and the exceptional projective space of
Proposition~\ref{blow} when $a=1$.

\subsection{Identification with a linked Grassmannian}
The equations \eqref{inc} are precisely the length-two linked
Grassmannian of Helm and Osserman \cite[Definition 2.1]{HO}.
This supplies a density statement for the incidence scheme in all
ranks. We spell out the application, as the fixed-chain fibre and
the moving graph have different dimensions.

\begin{corollary}\label{generalgraph}
For $0<q<n$ the full incidence scheme of
Proposition~\ref{incidence} is the schematic closure of the graph
of $W\mapsto f_x W$ over $x\ne0$. It is flat over $\mathbb A^1_x$
and is reduced and Cohen--Macaulay, with reduced fibres.
\end{corollary}
\begin{proof}
The base is regular and integral. Both ambient bundles are the
trivial bundle with fibre $V$. The composites of the two maps are
$x$ times the identity. At zero their images are respectively
$V_2,V_1$ and their kernels $V_1,V_2$. In particular the ranks
sum to $n$ there and never have smaller sum. The successive-map
condition of the linked Grassmannian definition is vacuous for two
bundles. Thus \cite[Theorem 4.1]{HO} gives flatness and the stated
properties of the scheme and its fibres. On the open $x\ne0$ the
conditions force $W'=f_xW$. Flatness over $k[x]$ implies injectivity
of localization at $x$ on each affine chart of the incidence scheme.
This is schematic density, proving the graph assertion.
\end{proof}

The flatness statement concerns the map to $\mathbb A^1_x$. The
projection subsequently forgetting $W'$ can have positive-dimensional
fibres over particular $(x,W)$. These fibres are what obstruct a
regular interchange, even though the full graph has good behaviour
over the parameter line.

\begin{corollary}
For every $0<q<n$ the reversed first step has no regular choice
on the entire parameter space. The statement remains true with
the four-step closure of Proposition~\ref{closedob}.
\end{corollary}
\begin{proof}
Reserve one basis vector $a_0$ in $V_1$ and $b_0$ in $V_2$.
Choose $q-1$ further vectors from the other $n-2$ basis vectors
and let $U$ be their span. For $\epsilon=0,1$ take the family
\[
             W_\epsilon=U+\langle a_0+\epsilon x b_0\rangle .
\]
On the generic locus the reversed plane is
$U+\langle a_0+\epsilon b_0\rangle$, since $f_x$ preserves $U$
there. The two special inputs agree and these two limits differ.
Apply separatedness of the Grassmannian. Appending the actual
inverse steps preserves equality of the two special inputs and
forces exactly the same first square.
\end{proof}

Thus one can resolve the choice by retaining a point of the linked
Grassmannian. In the case $q=1$ the explicit blow-up gives local
coordinates on that resolution. For larger $q$ the incidence
equations give the quotient and the reversed chain without any choice
of projective coordinates.

\section{Periodic chains and cuts}\label{sec:periodic}

\subsection{The indexing convention}
Fix an automorphism of $X$ and denote its pullback by $F$. All
identities of iterated pullbacks use their canonical identifications.
Fix $m\ge1$ labels with Cartier divisors $D_i$. A closed staircase
is a chain
\[
         M_0\dashrightarrow M_1\dashrightarrow\cdots
           \dashrightarrow M_m\xrightarrow{\sim}FM_0
\]
where step $i$ has support $D_i$. If matchings are imposed, the
last isomorphism respects the specified transport. Repeat by every
power $F^h$ and use the closing map to identify adjacent endpoints.
The event $(i,h)$ has support $D_{i,h}=F^hD_i$. Order events first
by $h$, then by $i$.

Let $e_i$ denote the standard basis vectors in $\Z^m$ and
$\one=\sum_i e_i$. A cut $v\in\Z^m$ includes the events $(i,h)$
with $h<v_i$. The original staircase consists of the cuts
\[
                   h\one+e_1+\cdots+e_j,\qquad 0\le j\le m .
\]

\begin{definition}
A history extending this staircase consists of bundles $M_v$ at all
cuts, modifications
\[
                     M_v\dashrightarrow M_{v+e_i}
                          \quad\text{at }D_{i,v_i},
\]
and compatible isomorphisms $M_{v+\one}\simeq FM_v$. The two composites
on each elementary square agree off its two supports. Restriction to
the displayed staircase is identified with the given chain, including
its closure. If types are prescribed, every translate of an edge
with the same event must have that event's type.
\end{definition}

The definition keeps a bundle at each vertex. A square commutes
on the common domain even when the two orders give different
intermediate submodules of a common rational bundle.

\begin{lemma}\label{paths}
Between two comparable cuts the composite of positive edges is
independent of the path on the complement of the intervening
divisors. On a finite box the identifications on the common
complement extend to all paths allowing reversed edges.
\end{lemma}
\begin{proof}
Two positive words with the same multiplicities differ by adjacent
interchanges. For each interchange use the corresponding square.
For arbitrary paths in a box identify every vertex with the least
vertex by a positive path. The preceding assertion identifies every
edge with the resulting change of coordinates, including its inverse.
\end{proof}

\subsection{A closed obstruction}
The graph example can be inserted into a periodic problem without
altering the failure of a section. Take $X=\mathbb A^1_t$ relative to
the parameter space $Y$ of Section~\ref{sec:graph} and take $F$ to
be the identity. Give four distinct labels the divisors
\[
                   (t=0),\quad (t=x),\quad(t=x),\quad(t=0).
\]
Use the staircase
\[
                       M\to M^-\to B\to M^-\to M
\]
with the last two rational arrows the actual inverses of the first
two in reverse order. Thus the closure and every identification on
the common complement are fixed.

\begin{proposition}\label{closedob}
There is no base-change compatible algebraic section from all these
closed staircases to histories of the indicated elementary types.
The same obstruction applies for an automorphism with a specified
identification $M\simeq FM$ when the starting bundle and its
trivialization are preserved.
\end{proposition}
\begin{proof}
The vertex at $e_2$ in the first square must give a reversed first
step for the two-step chain, since $e_1+e_2$ is already a staircase
vertex. On the disjoint locus this first step is forced by
Proposition~\ref{disjoint}. In the two traits above, the entire
special staircases agree, including both inverse arrows and the closing
identification. A section would give the same upper line on both
special fibres, contrary to the two distinct limits. The argument
uses only the first square and the fixed closure, so the final
identification can equally be any given compatible one as stated.
\end{proof}

This proves Theorem~\ref{intro}. It is a nonexistence result for a
rule in families. It does not imply nonexistence of a history for
a single special chain.

\section{Extension with fixed incidence}

\subsection{Hypotheses}
Assume that any two event divisors coincide as effective Cartier
divisors or have disjoint supports. For each $i$ no two nonempty
$D_{i,h}$ coincide as $h$ varies. We omit empty divisors, whose
comparisons are everywhere invertible, retaining their identifications.
The assumptions concern the whole base, including its nilpotents.
After base change we require that the incidence under discussion
remain fixed.

A type here is a condition on an ordered pair of lattices with their
rational identification, local along the divisor and invariant under
isomorphisms of such pairs. Examples include the bounds above or
a specified elementary rank. Fix for each event an integer $b_{i,h}$
compatible with translation by $F$. A step $M\to N$ with divisor $D$
has normalized type obtained from the pair
\[
                         M,\quad J_D^{-b_{i,h}}N .
\]
Assume at each common support that all events have the same normalized
type. We require these conditions invariant under tensoring both
lattices with the same line, which holds for the examples.
More precisely one chooses a common condition for the normalized
steps at that support, so assigning any one of them to any event
there is allowed.

\subsection{A finite interval of periods}
Fix $v$ and choose $a\le\min_i v_i$, $b\ge\max_i v_i$.
Use the finite portion of the staircase with $a\le h<b$. There are
finitely many different supports. For each such divisor $D$ take
the open complement $U_D$ of the other supports. Together with the
common complement these opens cover $X$. On $U_D$ suppress the
everywhere invertible steps, using their isomorphisms. The result is
a local chain $N_0,\ldots,N_l$ of events at $D$ in their original
order. We regard each as identified with the source off $D$.
If the successive central exponents are $b_1,\ldots,b_l$, put
\[
              \overline N_j=J_D^{-\sum_{h=1}^j b_h}N_j .
\]
Every adjacent pair of the barred chain has the common normalized
type, since both entries have been twisted by the same previous
correction in addition to the current normalization.

Let $S_D(v)$ be the set of events at $D$ in this interval with
$h<v_i$. Set
\[
      c_D(v)=|S_D(v)|,\qquad
      b_D(v)=\sum_{(i,h)\in S_D(v)}b_{i,h}.
\]
The required local vertex is
\begin{equation}\label{prefix}
                       J_D^{b_D(v)}\overline N_{c_D(v)} .
\end{equation}
The prefix is taken in the given order, even when the set of included
events is not a prefix. Only the number of normalized steps and the
sum of the actual central exponents enter this formula.

\begin{lemma}\label{window}
The bundles \eqref{prefix} glue canonically to a vertex $M_v$,
independent up to coherent isomorphism of the finite interval.
At a staircase cut the result is the specified vertex.
\end{lemma}
\begin{proof}
Use $F^a M_0$ on the complement and identify each prescription there
by the staircase comparisons. Powers of a Cartier ideal have their
canonical trivializations on this complement. The overlaps of two
different $U_D$ lie in it, so the gluing cocycle holds. At an actual
staircase cut the included events are a prefix at every support.
The correction and its inverse then cancel.

Enlarging the interval above appends only excluded events. At a new
support the answer is the original local source. Enlarging below
prepends only included events. At an old support, if this adds $k$
events and total exponent $b'$, the new prefix has length $k+c_D(v)$
and the added correction $-b'$ cancels the added exponent $b'$.
At a newly introduced support all prepended steps are taken, so their
target is the old starting bundle in the neighbourhood of that support.
On the common complement identify the old and new starting bundles
by the prepended comparisons. These identifications compose for nested
intervals by associativity. A common enlargement compares any two.
\end{proof}

\subsection{Edges, squares and periodicity}
Choose one interval for a finite box of cuts. On an edge in direction
$i$ precisely one event is added. Only the count at $D_{i,v_i}$
changes, and there it increases by one. In \eqref{prefix} the new
normalized step has the correct type and its central correction is
$b_{i,v_i}$. The comparison elsewhere is the identity in the common
coordinates. This supplies all required edges.

On either path around a square the identifications on the common
complement are the staircase identifications. They agree by
construction. At an equal support the two paths use the same two
consecutive normalized steps with the same total central correction.
At different supports each path is obtained by the disjoint gluing
of Proposition~\ref{disjoint}. Formula \eqref{prefix} assigns just
one vertex to any given cut, independently of the face from which
it is reached. The interval comparisons respect the edges by the
same cancellations as in Lemma~\ref{window}.

Translating the interval by one translates every ordered local list
by $F$ and carries $S_D(v)$ to $S_{FD}(v+\one)$. This gives the
periodic identification, and iteration gives its coherence for all
periods. Matchings are transported by Lemma~\ref{transport} on the
common localization. Every operation commutes with the stated base
changes, since the ideals remain Cartier and the incidence is
unchanged. This completes the proof of Theorem~\ref{introhist}.

\begin{example}
Suppose two events at the same divisor are lower line steps.
There is no need to identify the two quotient lines. When exactly
one event is included, use the first lowered lattice for either
singleton. When both are included use the second lattice. This
extends the staircase even if the second quotient does not come
from a quotient of the original fibre. In particular the rule
depends on the ordered input. Extracting another ordered path
and applying the rule to that path is a separate operation.
\end{example}

\subsection{Unequal types and local cubes}
For a support $D$ write $E_D$ for its set of events over all periods.
There are at most $m$ by no return. A local cube assigns a lattice
to every subset of $E_D$ and an allowed step to every inclusion
adding one event. The squares commute away from $D$ and the prefixes
give the restricted staircase. One works on germs of neighbourhoods
of $D$, using the identifications from steps away from $D$. Only
finitely many steps are involved in identifying any two specified
vertices. We require the choices equivariant for $F$.

\begin{proposition}\label{cube}
Under the fixed-incidence and no-return hypotheses the existence of
a history with prescribed edge conditions is equivalent to the
existence of such local cubes with the given identifications.
\end{proposition}
\begin{proof}
For necessity choose an interval containing every event of $E_D$.
Inside its box one realizes any subset by setting the coordinate for
an event $(i,h)$ to $h$ or $h+1$ according to exclusion or inclusion.
No coordinate receives two instructions. In a neighbourhood of $D$
all other steps in this finite box are isomorphisms. By
Lemma~\ref{paths} and faithfulness off a Cartier divisor, the
identifications along these isomorphisms are independent of their
order. In particular the chosen representatives of prefix subsets
identify with the actual staircase prefixes. Changing the interval
uses finitely many further such identifications. This gives the
required germs, with periodicity induced from the history.

Conversely, for a finite interval restrict each cube to the face on
which earlier events are included and later events excluded. Use
the subset selected by the cut in place of \eqref{prefix}. Shrink
each of these finitely many neighbourhoods away from the other
supports, and add the common complement. The same gluing proof works.
The face restrictions make interval enlargement transitive. All
edges and squares now come from the given cubes, including the
specified periodic identifications.
\end{proof}

For instance suppose that near each support the staircase has a
simultaneous splitting into lines, compatible with periodicity.
For each line and each subset of events take the sum of the
corresponding exponents and multiply that line by the indicated
ideal power. Direct sum gives the required cube for arbitrary
lists of exponents. This is a sufficient extra choice. A sequence
of unrelated splittings of the steps would not define this cube.

\section{Rigidity under independent translations}\label{sec:rigidity}

\subsection{An affine formulation}
Let $A$ be a domain, with commuting automorphisms $\sigma_i$,
$1\le i\le m$. We use the same letters for scalar transport.
Suppose given invertible nonzero prime ideals $J_{i,h}$, $h\in\Z$,
with
\[
                \sigma_j J_{i,h}=J_{i,h+\delta_{ij}} .
\]
In each slot assume different translates are distinct. Assume
distinct primes in this list are incomparable. In fact the displayed
action forces primes in different slots to be distinct when it acts
on a single ring. We give a varying-ring version below in which they
can coincide. Let $K$ be the fraction field, and work inside $K^n$
with the usual coordinatewise semilinear transport.

\begin{definition}
A finite projective lattice $M\subset K^n$ of full rank satisfies the
one-divisor shift condition if
\[
                     \sigma_i M=M\quad\text{off }V(J_{i,0})
\]
for each $i$. A rational map $T:K^n\to K^{n'}$ has finite support
relative to two lattices if it maps the source to the target away
from a finite union of the indicated divisors.
\end{definition}

The equalities are in a fixed rational frame. In an invariant
formulation one supplies identifications of the rational spaces
under the shifts and asks that the rational map intertwine them.

\begin{theorem}\label{rigid}
Let $M,N$ satisfy the one-divisor shift condition. A rational map
$T$ with finite support from $M$ to $N$, invariant under the
indicated transports, maps $M$ into $N$ everywhere. In particular
if two such lattices agree off a finite union of translates they
agree integrally.
\end{theorem}
\begin{proof}
Fix one prime $\mathfrak p$ of the support. We choose a displacement
$v$ depending on this prime. If $J_{i,t}=\mathfrak p$ and $t\ge0$,
take $v_i$ sufficiently negative. If $t<0$, take it sufficiently
positive. If no such $t$ exists choose any displacement. We can
simultaneously ensure that no shifted member $J_{i,h+v_i}$ of the
finite support list equals $\mathfrak p$. Indeed the forbidden
values form a finite set. The traversed interval
\[
             \min(0,v_i)\le h<\max(0,v_i)
\]
does not contain $t$ by the choice of direction.

Localize at $\mathfrak p$. All traversed ideals are units there by
incomparability. Iterating the shift conditions gives
$M_{\mathfrak p}=(\sigma^v M)_{\mathfrak p}$ and similarly for $N$.
The shifted map is regular there by choice of displacement. Transport
invariance gives regularity of $T$ at $\mathfrak p$.

We justify the return from these localizations. Work on an affine
open trivializing the finite list of ideals and both bundles. For
each matrix entry write a numerator over a product of the corresponding
equations, possibly with repetitions. This is possible by regularity on
the principal complement. For a denominator $z$ with proper prime
ideal, regularity at $(z)$ implies that the numerator maps to zero
in the fraction field of $A/(z)$ on this chart. It is therefore zero
modulo $z$. Cancel $z$ and repeat. If a prime does not meet the
chart its equation is a unit. The resulting regular maps agree on
overlaps by rational uniqueness. Apply the result to the identity
in both directions for the last assertion.
\end{proof}

This proof does not deduce integrality from a general intersection
of height-one localizations. Only the displayed possible denominators
are involved. It works without a noetherian or normality hypothesis
on $A$.

\subsection{Varying marked rings}
In arithmetic examples the shift changes a test rather than giving
independent automorphisms of its ring. Here is a formulation in
which the prime-by-prime choice in the proof is explicit.

\begin{corollary}\label{vary}
Suppose tests $x$ carry rings $A_x$ with identified rings at all
translates $x+v$. Suppose
\[
                J_{i,h}(x+v)=J_{i,h+v_i}(x).
\]
On each test let the active ideals be nonzero invertible primes,
incomparable when distinct, and without return in one slot.
Allow inactive ideals to be units. Suppose inactivity is constant
along each slot. Assume a family of lattices in identified rational
spaces satisfies $M(x+e_i)=M(x)$ off $J_{i,0}(x)$ and similarly for
$N$. A transported rational map regular off a common finite list on
every test is integral on every test.
\end{corollary}
\begin{proof}
At $x$ perform the displacement argument separately for each prime
appearing there. Several slots can now place that prime at different
indices $t$. Choose the sign in each slot separately. The step
comparisons between $x$ and $x+v$ are integral and invertible at
the chosen prime. The map at $x+v$ is regular there since its finite
list is the translated list. This gives exactly the local assertion
of Theorem~\ref{rigid}. The cancellation argument takes place on
$x$ alone.
\end{proof}

\begin{example}
Let $C$ be an algebraically closed perfectoid field of characteristic
$p$ with its rank-one valuation ring, and let $A=W(\OO_C)$. Take
mixed-characteristic untilts with integral kernels $J_{i,0}$ and
put $J_{i,h}=\ph^h J_{i,0}$. These are principal primes since the
quotients are valuation domains \cite{Dia}. They become maximal
after inverting $p$, and are saturated for $p$, so distinct ones
are incomparable. To see no return, use a primitive equation
$[\varpi]-p$ for a chosen mark, obtained from compatible roots of
$p$ in its algebraically closed untilt. The absolute value of
$\varpi$ in the tilt is strictly between zero and one. Translating
by a nonzero power of Frobenius changes its absolute value, whereas
vanishing at the original mark would require the original absolute
value. Thus the hypotheses hold for a family obtained by translating
the marked identifications. Coincidences between slots are allowed.
\end{example}

For a product of such test rings, with principal denominators
nonzero on every active coordinate and units elsewhere, cancellation
can be carried out in the product. After clearing a denominator the
residue of each numerator vanishes in every active factor. Reduction
of a product by a principal element is the product of the reductions,
so the numerator is divisible in the product. Repeat for each factor
of the denominator. The argument works for finite projectives by
passing to matrix summands. One must first have a finite common
denominator on the chart. The localization of an infinite product
need not contain all tuples of fractions.

\section{Translated line modifications}

\subsection{Profiles of powers}
We compute explicitly what happens if one permits translated divisors
at an intermediate vertex. Use the single-ring notation above.
Assume there are invertible integral ideals $K_{i,h}$ satisfying
\[
 K_{i,h+1}=J_{i,h}K_{i,h},\qquad
 \sigma_j K_{i,h}=K_{i,h+\delta_{ij}}.
\]
Assume that $K_{i,a}$ is a unit at $J_{i,h}$ for $a\le h$ and at
the primes of the other slots. All comparisons use the identity in
the fraction field. Products with negative exponents are fractional
ideals.

Consider functions $f_i:\Z\to\Z$ equal to a constant $w_i$ far to
the left and zero far to the right. Define the line
\begin{equation}\label{profile}
             P(f)=\prod_i K_{i,a}^{w_i}
                      \prod_{i,\ h\ge a} J_{i,h}^{f_i(h)}
\end{equation}
for any sufficiently negative common cutoff $a$. The second product
has only finitely many nonunit exponents. Decreasing $a$ by one
preserves the expression by the recurrence. The original untranslated
tail $K_{i,0}$ has profile $1$ for $h<0$ and zero otherwise in
its own slot. A lower line step adds a point mass and an upper
step subtracts it.

\begin{proposition}\label{profiles}
One has $P(f)\subset P(g)$ if and only if $f_i(h)\ge g_i(h)$
for every $i,h$. The smallest set of translated divisors outside
which the two lattices $P(f)$ and $\sigma^vP(f)$ agree is indexed by
\[
                  \{(i,h):f_i(h-v_i)\ne f_i(h)\}.
\]
In particular the one-divisor shift condition holds precisely for
the original products $\prod_i K_{i,0}^{w_i}$.
\end{proposition}
\begin{proof}
Sufficiency of the inequalities follows by dividing the two formulas
at a common cutoff. The exponents of all integral factors in the
ratio are nonnegative, including the initial ones. For necessity fix
$i,h$, choose $a\le h$ below all defects and localize at $J_{i,h}$.
The only remaining factor is the power indexed by $(i,h)$.
Distinct powers of the proper invertible ideal are strictly ordered,
giving the required inequality.

Transport in \eqref{profile} replaces $f_i(h)$ by $f_i(h-v_i)$.
Its difference from the original profile has finite support. The
ratio formula gives sufficiency of this list and localization proves
necessity of every member. For $v=e_i$ the difference must vanish
away from $0$. Hence $f_i$ is constant on the negative integers
and on the nonnegative integers separately. The second constant
is zero. This proves the last assertion.
\end{proof}

\begin{remark}
On a specialized family with coincident primes one must sum the
orders at each actual prime before testing the minimal support.
The formula with distinct indices is valid on a universal family
when it can be tested at a member isolating each desired index.
For example marks at distinct rational primes separate the slots
in the product of the active Witt blocks. In the cyclotomic notation
of \cite{DA} the generator of $K_{i,a}$ is
$\ph^a([\epsilon^{1/p}]-1)$. At $J_{i,h}$ for $h\ge a$ its image is
a primitive root of order $p^{h-a+1}$ minus one, hence nonzero.
This verifies the unit test after localization at the kernel.
\end{remark}

\subsection{Closure of a word}
In the notation of \eqref{profile} let a word of signed line
steps have total signed multiplicity $d_i(h)$ at each translate.
Its endpoint is the lattice with profile $f+d$. Thus closure to the
$v$-translate with the fixed rational identity is equivalent to
\begin{equation}\label{close}
                      d_i(h)=f_i(h-v_i)-f_i(h).
\end{equation}
The equality is simultaneous for all slots. An inverse pair gives
zero right hand side for $v=0$ but retains a nontrivial middle
lattice. For the single defect $f_i=\one_{\{0\}}$ and $v_i=1$
the difference is $\one_{\{1\}}-\one_{\{0\}}$. Both divisors
are needed for the comparison even though the lattice itself was
obtained by one lower step.

\begin{proposition}
In one slot with displacement $v>0$, any finitely supported signed
multiplicity $d$ occurs in \eqref{close} for a profile with prescribed
left constant $w$ if and only if
\[
                  \sum_{h\equiv r\bmod v}d(h)=w
                       \quad(0\le r<v).
\]
In that case the profile is unique.
\end{proposition}
\begin{proof}
Sum \eqref{close} over a residue class. The telescoping differences
leave the left constant minus the right constant. Conversely set
\[
                            f(h)=\sum_{j\ge1}d(h+jv).
\]
The sum is finite for each $h$, satisfies \eqref{close} and vanishes
for large $h$. The residue conditions give $f(h)=w$ for sufficiently
negative $h$. The difference of two solutions is periodic and zero
on a right half-line, hence zero.
\end{proof}

\subsection{What closure does not supply}
The profile computation solves an endpoint problem in rationally
identified lines. In a split sum with a chosen decomposition it can
be applied line by line. An arbitrary upper flag is extra information.
Already the two specializations in Theorem~\ref{intro} have identical
endpoints at the collision and the same closed word there. The
obstruction is to choosing the other intermediate lattice in a way
compatible with both generalizations. This explains the different
roles of fixed incidence in Theorem~\ref{introhist} and of independent
translation in Theorem~\ref{rigid}.

\end{document}